\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
  \pdfglyphtounicode{nequal}{2260}
\fi
\usepackage{xcolor}
\usepackage{enumitem,microtype,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Simultaneous minimum point degrees}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Conditional Minimum Degrees of Points on Products of Curves},
  pdfkeywords={Closed points, effective zero-cycles, index, products of curves, number fields}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\inv}{inv}
\DeclareMathOperator{\ind}{ind}
\setlist{itemsep=2pt,topsep=4pt}

\allowdisplaybreaks[2]
\begin{document}
\title{Conditional Minimum Degrees of Points on Products of Curves}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Suppose that a specified subfamily of varieties has rational points
over an extension field. What is the least degree of a further
extension giving points on a second subfamily, in the worst case?
We classify these numbers simultaneously for all pairs of subfamilies,
both without restriction and, separately for each prime $p$, with
the degree required to be prime to $p$. Two normalizations, a multiplicative
triangle inequality and a compatibility condition between primes
suffice. Over any prescribed number field, one family of products of
curves realizes the entire table. For each source, a single cyclic
extension of the smallest possible degree attains every bound in
its row. We also realize tables of effective zero-cycle degrees under
a divisibility hypothesis on their indices, automatic for squarefree
total index. An explicit pair of curves shows that this divisibility
hypothesis is not necessary. The construction of the tables combines
local Brauer invariants with
exact control of the closed points of bounded degree on covers of curves.
\end{abstract}



\section{Minimum degrees with specified rational points}

A variety of index one can have no rational point. Even its least
closed-point degree need not say how far one must go to find a point
of odd degree. With several varieties there is another constraint.
A field chosen to give a point on one of them may already lower the
least degree needed for a point on another. We determine which
collections of such bounds can hold simultaneously. The field at which
a bound is sharp is part of the problem.

Let $n\ge 1$, write $[n]=\{1,\dots,n\}$, and let $X_1,\dots,X_n$
be smooth projective geometrically integral varieties over a field $K$.
For $A\subseteq[n]$ put
\[
 P_A=\prod_{i\in A}X_i,\qquad P_\varnothing=\Spec K.
\]
For $F/K$ and a nonempty variety $Y$ over $K$, let
$o_F^{(0)}(Y)$ be the minimum of $[E:F]$ over finite extensions $E/F$
with $Y(E)\ne\varnothing$. For a prime $p$, define $o_F^{(p)}(Y)$
by restricting to $p\nmid [E:F]$, with minimum $\infty$ for the
empty set. These minima can equivalently be taken over residue
degrees of closed points of $Y_F$, since each such $E$ contains the
residue field of its image point. We allow $F/K$ to be arbitrary.
For $r=0$ or a prime, set
\begin{equation}\label{eq:relativetable}
 d^X_r(A,B)=\sup_{\substack{F/K\\P_A(F)\ne\varnothing}}
                   o_F^{(r)}(P_B).
\end{equation}
The unrestricted quantity is finite. A closed point on $P_B$
base changes to a finite scheme of the same degree, and some
residue degree is at most that degree. The equality $d^X_0(A,B)=1$
holds precisely when, over every extension,
points on the varieties indexed by $A$ imply points on those
indexed by $B$.

\begin{theorem}[Simultaneous realization]\label{thm:allprimes}
For $A,B\subseteq[n]$, prescribe positive integers $d_0(A,B)$
and, for each prime $p$, values $d_p(A,B)$ that are positive
integers prime to $p$ or $\infty$. These functions occur together
as the tables \eqref{eq:relativetable} over some field if and only if
the following conditions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For $r=0$ and for each prime $r$, one has
\begin{equation}\label{eq:relativeaxioms}
 \begin{gathered}
 d_r(A,\varnothing)=1,\qquad d_r(A,A\cup B)=d_r(A,B),\\
 d_r(A,C)\le d_r(A,B)d_r(B,C)
 \end{gathered}
\end{equation}
for all $A,B,C$. A product involving $\infty$ is $\infty$.
\item At each entry, every finite value $e=d_r(A,B)$ satisfies
\begin{equation}\label{eq:simultaneouscompat}
 d_0(A,B)\le e,\qquad d_q(A,B)\le e
                  \quad\text{for every prime }q\nmid e.
\end{equation}
\end{enumerate}
For any prescribed number field $K$, every admissible collection
is realized by one list of products of smooth projective geometrically
integral curves over $K$, allowing empty products. For every $A$
one can arrange a single finite extension $L_A/K$ with
\begin{equation}\label{eq:mainfield}
 \begin{gathered}
 [L_A:K]=d_0(\varnothing,A),\qquad P_A(L_A)\ne\varnothing,\\
 o_{L_A}^{(r)}(P_B)=d_r(A,B)
       \qquad\text{for every }B\text{ and every }r.
 \end{gathered}
\end{equation}
The fields $L_A/K$ can all be chosen cyclic, with $L_\varnothing=K$.
The distinct curve factors may be chosen so that their genera are
pairwise distinct, their geometric gonalities are pairwise distinct,
and both invariants exceed any prescribed bound.
\end{theorem}

The degree in \eqref{eq:mainfield} is minimal. Indeed,
Lemma~\ref{lem:rowgeneric} applied to the empty source gives
$d_0^X(\varnothing,A)=o_K^{(0)}(P_A)$. Also, taking $e=d_0(A,B)$
in \eqref{eq:simultaneouscompat} gives $d_q(A,B)=d_0(A,B)$ for
$q\nmid d_0(A,B)$. Thus only finitely many primes can change the
table. In fact the same construction supplies a cyclic field attaining
the entire row for each finite choice of the source degree
$d_s(\varnothing,A)$, including the prime-to-$s$ minimum for any
prime $s$ for which it exists. The fields here belong to a chosen
realization. Example~\ref{ex:quadratic} illustrates why this
qualification matters.

\begin{example}[A point degree that constrains several primes]
Take $n=2$ and set all entries with $B\subseteq A$ equal
to one. On every other entry put
\[
              d_0=6,\qquad d_2=9,\qquad d_3=10,\qquad
                        d_q=6\quad(q\ge5).
\]
These values satisfy both conditions. Here the smallest degree
is six, the first odd degree is nine, and degree ten is the first
one prime to three. The index of the full product is one, since $6,9,10$
have gcd one. Replacing nine by seven
while keeping ten is impossible, since seven is already prime
to three. Thus separate classifications at each prime would
miss a genuine restriction.
\end{example}

\subsection*{Relation to earlier results}

For a fixed smooth projective geometrically integral variety of
positive dimension over a number field, all sufficiently large
multiples of its index occur as closed-point degrees
\cite[Proposition~7.5]{GLL}, \cite[Theorem~2.4]{CMP}.
Creutz and Viray \cite{CV} study degree sets over Henselian fields
using models over valuation rings. Berg et al.~\cite{Berg} study
degrees giving Zariski dense sets on products of curves. Their
Remark~3.7 also gives an example directly relevant to the index
condition in Section~\ref{sec:boundary}. Our question concerns simultaneous
constraints on many products, including small degrees and the effect of
requiring points on a source product.

Several results concern the prescription of points on one curve.
Poonen \cite[Theorem~1.1]{PoonenCount} prescribes the number of rational
points over global fields while retaining points over all completions.
Santicola \cite[Theorem~1]{Santicola} prescribes a finite rational
point set in projective space over $\QQ$.
Liu and Lorenzini \cite[Theorem~2.1(a)]{LL} realize lists of
residue fields on hyperelliptic curves for total degree at least seven.
For a given curve over $\QQ$, Buonerba
\cite[Theorem~9.1]{Buonerba} constructs a degree-$24$ cover whose
rational points map bijectively onto a prescribed finite set.
For bounded degrees, Ganz \cite[Appendix~D.2]{Ganz} states an exact
prescription of the low-degree points of a curve over $\QQ$ by a
finite \'etale scheme. Pineda Montoya \cite[Theorem~F]{PM} prescribes
point sets over bounded-degree extensions of a number field. Taking
distinct Galois orbits of primitive elements recovers the prescription
of residue fields without a specified target curve.

We give a direct proof with prescribed images on an arbitrary base
curve in Lemma~\ref{lem:exactlow}. The map to that curve preserves
a divisibility condition in all degrees. To obtain an entire table
we must also control which marked fields can occur together in a
small extension of a source field. Section~\ref{sec:mono} passes to
effective zero-cycles. Section~\ref{sec:cover} gives the combinatorial
rules for the fields and Section~\ref{sec:curves} constructs the
curves. Section~\ref{sec:apps} treats point implications, individual
closed points in finite degree ranges and the limits of the minimum
degree data. Section~\ref{sec:boundary} gives explicit equations for
two curves whose product has index equal to the product of the two
indices, even when these have common prime factors.

\section{Effective degrees and minimum degrees}\label{sec:mono}

Write $\mathbb N_0=\ZZ_{\ge0}$. For a nonempty proper variety $Y/F$
write $\mathcal D_F(Y)$ for the additive submonoid of $\mathbb N_0$
generated by the degrees of its closed points. Its elements are the
degrees of effective zero-cycles, including zero. Its gcd is the
index $\ind(Y)$. In expressions with a field subscript we tacitly
base change the variety to that field.

\begin{lemma}[One generic field for each row]\label{lem:rowgeneric}
For the varieties above one has
\begin{equation}\label{eq:wholeD}
 \mathcal D_X(A,B):=
     \bigcap_{\substack{F/K\\ P_A(F)\ne\varnothing}}\mathcal D_F(P_B)
         =\mathcal D_{K(P_A)}(P_B).
\end{equation}
In particular $d_r^X(A,B)=o_{K(P_A)}^{(r)}(P_B)$ for every $r$.
\end{lemma}
\begin{proof}
The generic field occurs in the intersection. For the other
inclusion, a closed point of degree $e$ on $(P_B)_{K(P_A)}$ gives
a rational map from $P_A$ to the projective Hilbert scheme of
length-$e$ subschemes of $P_B$. Whenever $P_A(F)\ne\varnothing$,
base change the map to $F$. Its domain of definition remains dense
since $P_A$ is geometrically integral. We may replace the target
by the reduced closure of the image, which is proper and integral.
Apply the Lang--Nishimura theorem \cite[Theorem~3.6.11]{Poonen}
at a smooth $F$-point of the source. This gives an $F$-point of
the Hilbert scheme.
The corresponding finite scheme yields an effective zero-cycle of
degree $e$ by weighting its points by their local lengths. Indeed,
for a finite scheme $Z$ over $F$,
\[
     \dim_F H^0(Z,\mathcal O_Z)
       =\sum_{z\in Z}\operatorname{length}(\mathcal O_{Z,z})
                    [\kappa(z):F].
\]
This formula also covers inseparable residue fields. The scheme may
have several support points or nontrivial multiplicities. Taking
sums proves \eqref{eq:wholeD}.

The least positive degree in a monoid of effective degrees is
already a closed-point degree. The same holds for the least degree
prime to $p$, if finite, since some summand must have degree
prime to $p$. Thus the generic field attains the supremum for
each minimum, including any infinite values.
\end{proof}

For an array of nonzero additive submonoids $S(A,B)\subseteq\NN_0$,
write $g(A,B)=\gcd S(A,B)$. Over a number field, taking a disjoint union
of spectra of fields of prescribed degrees produces the monoid
they generate \cite[Proposition~19.1]{GanzLines}. Here we require
geometrically integral products and compatibility across all sources.
The rules for effective degrees are
\begin{equation}\label{eq:monoidaxioms}
 \begin{gathered}
 S(A,\varnothing)=\NN_0,\qquad S(A,A\cup B)=S(A,B),\\
 S(A,B)S(B,C)\subseteq S(A,C)
 \qquad(A,B,C\subseteq[n]),
 \end{gathered}
\end{equation}
where multiplication of sets means taking all pairwise products.
We use one further condition on the indices,
\begin{equation}\label{eq:lcm}
 g(A,C)\mid\lcm\bigl(g(A,B),g(B,C)\bigr)
                 \qquad(A,B,C\subseteq[n]).
\end{equation}

\begin{theorem}[Realization of effective degrees]\label{thm:monoid}
Every table $\mathcal D_X$ satisfies \eqref{eq:monoidaxioms} over
any field. Conversely, if $S$ satisfies \eqref{eq:monoidaxioms}
and \eqref{eq:lcm}, there is a realization $\mathcal D_X=S$ by
products of curves over any prescribed number field, with the
genus and gonality conditions of Theorem~\ref{thm:allprimes}.
In particular, when $g(\varnothing,[n])$ is squarefree, including
one, the rules \eqref{eq:monoidaxioms} alone suffice.

In this realization one can arrange, simultaneously for all $A$,
cyclic extensions $L_A/K$ with $P_A(L_A)\ne\varnothing$ and
\begin{equation}\label{eq:sharpfield}
 [L_A:K]=\min\big(S(\varnothing,A)\setminus\{0\}\big),
 \qquad \mathcal D_{L_A}(P_B)=S(A,B)\quad\text{for all }B.
\end{equation}
For each nonempty $A$ one may also specify a finite set of positive
degrees from $S(\varnothing,A)$. For each listed degree there is a
closed point on $P_A$ of that degree whose residue field is cyclic
over $K$ and gives the same row equalities.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:allprimes} assuming Theorem~\ref{thm:monoid}]
The two normalizations follow from the definition. For the
triangle inequality, start over any field supplying $P_A$ and
first obtain points on $P_B$, then on $P_C$. The two degrees
multiply and being prime to $p$ is preserved. If a bound on the
right is infinite the inequality is automatic. For compatibility,
Lemma~\ref{lem:rowgeneric} gives one field on which all the
minima in the row are attained. Any minimum point degree there
qualifies for each restriction it satisfies.

For sufficiency define, in each entry,
\begin{equation}\label{eq:maxmonoid}
 S=\{0\}\cup
 \{m\ge1:m\ge d_0,\ m\ge d_q\ \text{for every prime }q\nmid m\}.
\end{equation}
Every monoid with these minima lies in $S$, since a positive
element $m$ bounds from above every minimum for which it qualifies.
Conversely, $S$ contains each finite prescribed minimum
by \eqref{eq:simultaneouscompat}, in particular $d_0$.
If $q$ does not divide a sum of positive integers, it does not
divide at least one summand, proving additivity. If $q$ does not
divide a product, it divides neither factor. The multiplication
rule therefore follows from the triangle inequalities for $d_q$
and $d_0$. The two normalization rules are immediate.

Only primes dividing $d_0$ can have a larger threshold. Thus $S$
contains all sufficiently large multiples of
$\prod_{q:\,d_q=\infty}q$, and every positive member is a multiple
of this product. Its gcd is exactly this squarefree integer, since two consecutive
multiples sufficiently far out already have that gcd. This computes
the gcd of the chosen $S$, without restricting the index of any other
realization of the minima.
Theorem~\ref{thm:monoid} applies over the prescribed field.
Formula~\eqref{eq:sharpfield} gives simultaneous attainment
because the relevant minima of the effective degrees are point
degrees. The additional source degrees in Section~1 form a finite
set for each $A$, so the last assertion of Theorem~\ref{thm:monoid}
applies. For $A=\varnothing$ all source minima equal one.
\end{proof}

\section{Which factors need a point?}\label{sec:cover}

We begin the proof of Theorem~\ref{thm:monoid}.
For necessity of \eqref{eq:monoidaxioms} the first two rules
are immediate. For the third, let $u\in\mathcal D_X(A,B)$ and
$v\in\mathcal D_X(B,C)$. Over any extension supplying $P_A$ choose
an effective cycle of degree $u$ on $P_B$. At each residue field
in its support take a cycle of degree $v$ on $P_C$. Push down and
add with the given multiplicities to obtain degree $uv$.

Henceforth suppose that \eqref{eq:monoidaxioms} holds.
It gives $S(A,B)=\NN_0$ for $B\subseteq A$. Inserting a step
of degree one at the beginning or end gives
\begin{equation}\label{eq:mono}
 S(A,B)\subseteq S(A',B')
       \quad\text{if } A\subseteq A'\text{ and } B'\subseteq B.
\end{equation}
Consequently $g(A,B)\mid g(\varnothing,[n])$. Taking gcds in
the product rule gives $g(A,C)\mid g(A,B)g(B,C)$, since the
gcd of all pairwise products is the product of the two gcds.
Thus squarefree $g(\varnothing,[n])$ implies \eqref{eq:lcm}.

\subsection*{The subsets separating a source from a target}

For each proper subset $H$ of $[n]$ we will construct one curve
$Z_H$. Set
\begin{equation}\label{eq:factors}
 X_i=\prod_{H:\,i\notin H} Z_H,\qquad
 R(A,B)=\{H\subsetneq[n]: A\subseteq H,\ B\not\subseteq H\}.
\end{equation}
A copy of $Z_H$ occurs in $P_A$ exactly when $A\not\subseteq H$.
Thus $R(A,B)$ indexes precisely the factors of $P_B$ missing from
$P_A$. Repeated factors need only one point, which can be used
in every copy.

For $T\subsetneq D\subseteq[n]$, choose a finite set $M(T,D)$ of
positive generators of $S(T,D)$, allowing extra positive elements
of that monoid. In $M(\varnothing,A)$ include all the additional
degrees requested in Theorem~\ref{thm:monoid}. Such finite
generating sets exist. In fact, if $a$ is the smallest positive
element of an additive monoid, its residues modulo $a$ form a
subgroup of $\ZZ/a\ZZ$. They are exactly the multiples of its gcd
modulo $a$. The least representatives in the monoid of the nonzero
occurring residues, together with $a$, generate the monoid. This also proves
that it contains all sufficiently large multiples of its gcd.

For fixed $r$, interpret $\log d_r(A,B)\le t$ as an implication
with budget $t$, with $\log\infty=\infty$. Then
\eqref{eq:relativeaxioms} gives the weighted Armstrong rules of
Naumov and Tao \cite[Section~5.2]{NT}. A target contained in the
source costs zero, adding the same set on both sides cannot raise
the cost, and costs add along paths. Conversely, augmenting
$A\to B$ by $A$ and using the free step $A\cup B\to B$ gives the
second normalization. The other rules follow directly.

A label $\lambda=(T,D,m)$ with $m\in M(T,D)$ is assigned to
each $H\in R(T,D)$. It will stand for one cyclic field $E_\lambda/K$
of degree $m$ supplying all these $Z_H$ at once. Write
$m_\lambda=m$. The assignment is the crossing condition for
a directed hyperedge at the cut $(H,[n]\setminus H)$
\cite[Definition~9.10]{NT}. The following argument uses the
corresponding reachability principle \cite[Lemmas~8.10 and~9.12]{NT}.
Here we need membership of the exact product in an additive
monoid, which may have gaps above its minimum.

\begin{lemma}[Products of degrees]\label{lem:chain}
If a collection of labels covers $R(A,B)$, meaning that every
$H$ there has at least one of these labels, the product of the
degrees of some distinct labels in the collection lies in $S(A,B)$.
The product of all the degrees also lies in $S(A,B)$.
\end{lemma}
\begin{proof}
Start with $H_0=A$. As long as $B\not\subseteq H_j$, choose a
label $(T_j,D_j,m_j)$ assigned to $H_j$ from the collection. Set
$H_{j+1}=H_j\cup D_j$. Since $T_j\subseteq H_j$ and
$D_j\not\subseteq H_j$, this strictly increases the set and gives
\[
 m_j\in S(T_j,D_j)\subseteq S(H_j,D_j)=S(H_j,H_{j+1}).
\]
The same label cannot be used again, because $D_j$ is contained
in every subsequent set. The process ends at some $H_k$ containing
$B$. Multiplication along the chain, followed by $1\in S(H_k,B)$,
gives $\prod_{j<k}m_j\in S(A,B)$, including the empty product
when $B\subseteq A$. Every positive integer multiple belongs to
the same monoid by addition.
\end{proof}

\begin{lemma}[Indices of the missing factors]\label{lem:lcm}
Let $\delta_H$ be the gcd of the degrees of all labels assigned
to $H$. Then $\delta_H=\gcd_{i\notin H}g(H,\{i\})$.
Condition \eqref{eq:lcm} is equivalent to the identities
\begin{equation}\label{eq:delta}
            g(A,B)=\lcm_{H\in R(A,B)}\delta_H
            \qquad\text{with }\lcm\varnothing=1.
\end{equation}
\end{lemma}
\begin{proof}
For every $i\notin H$, all generators from $(H,H\cup\{i\})$
are assigned to $H$. Conversely, if $(T,D,m)$ is assigned there,
take $i\in D\setminus H$. By \eqref{eq:mono},
$m\in S(H,\{i\})$. This proves the first formula. Similarly,
for $H\in R(A,B)$ all generators from $(A,A\cup B)$ occur at $H$,
so $\delta_H\mid g(A,B)$.

Assume \eqref{eq:lcm}. Fix a prime $p$ with
$a=v_p(g(A,B))>0$ and take $H\supseteq A$ maximal subject to
$v_p(g(H,B))\ge a$. Since $B\not\subseteq H$ we have $H\in R(A,B)$.
For every $i\notin H$ maximality gives
$v_p(g(H\cup\{i\},B))<a$. Now
\[
 g(H,B)\mid\lcm\bigl(g(H,\{i\}),g(H\cup\{i\},B)\bigr)
\]
by \eqref{eq:lcm} and normalization. Hence $p^a\mid\delta_H$.
This proves \eqref{eq:delta} one prime at a time.
Conversely, $R(A,C)\subseteq R(A,B)\cup R(B,C)$, so
\eqref{eq:delta} implies \eqref{eq:lcm}.
\end{proof}

\begin{example}[Scope of the index condition]\label{ex:scope}
Fix a prime $p$. Taking $S(A,B)=p^2\NN_0$ for $B\not\subseteq A$
and $\NN_0$ otherwise satisfies both rules
\eqref{eq:monoidaxioms} and \eqref{eq:lcm}, even though the
total index is $p^2$. For $n=2$ the array
$S(A,B)=p^{|B\setminus A|}\NN_0$ satisfies
\eqref{eq:monoidaxioms} by the triangle inequality for
$|B\setminus A|$. The path $\varnothing,\{1\},\{1,2\}$ has
successive indices $p,p$ and direct index $p^2$. This rules out
\eqref{eq:delta} for this array. Proposition~\ref{prop:two} realizes this
very array by a different construction.
\end{example}

\begin{example}[Two coprime costs]\label{ex:two}
For $n=2$ take $c_1=4$, $c_2=3$ and set
$S(A,B)=(\prod_{i\in B\setminus A}c_i)\NN_0$.
Each missing index on a direct step must be missing on at least
one of two consecutive steps. Coprimality therefore gives
\eqref{eq:lcm} and the product rule. The factors and their
divisibility conditions are
\[
 X_1=Z_\varnothing\times Z_{\{2\}},\quad
 X_2=Z_\varnothing\times Z_{\{1\}},\qquad
 (\delta_\varnothing,\delta_{\{1\}},\delta_{\{2\}})=(1,3,4).
\]
The degree-$12$ label from $\varnothing$ to $\{1,2\}$ supplies
all three factors. The degree-$4$ label from $\varnothing$ to
$\{1\}$ supplies the two factors of $X_1$. Over its field,
the least further degree for $X_2$ is three, attained by adjoining
the degree-$3$ field from $\{1\}$ to $\{1,2\}$. Thus the full product
has no point of odd degree over $K$ and has one of degree three
over the chosen quartic field.
\end{example}

\section{Prescribing the points on the auxiliary curves}\label{sec:curves}

\subsection{Interpolation of residue fields}

The construction separates two tasks. First a curve of high
gonality leaves just a finite set of low-degree points to consider.
Then a cover removes the undesired points and retains one lift
above each mark. The argument gives existence and does not require
an algorithm for enumerating the finite set.

\begin{lemma}[Exact interpolation of residue fields]\label{lem:exactlow}
Let $K$ be a number field, let $M\ge1$ be an integer, and let $F_1,\ldots,F_s$
be a finite list of extensions of $K$ of degrees at most $M$,
allowing repetitions and the empty list. Let $V/K$ be any smooth
projective geometrically integral curve, and prescribe a point
$x_j\in V(F_j)$ for each $j$. For the statement without prescribed
images one may take $V=\mathbb P^1$.
There is a smooth projective geometrically integral curve $C/K$
with a nonconstant morphism $\pi:C\to V$ such that the closed points
of $C$ of degree at most $M$ consist of exactly $s$ distinct points
$P_1,\ldots,P_s$. Under suitable identifications
$\kappa(P_j)\simeq F_j$ as $K$-fields, their images as $F_j$-points
are the prescribed $x_j$. Both the genus and geometric gonality
can be required to exceed any given bound.
\end{lemma}
\begin{proof}
\emph{Step 1. A preliminary curve with only finitely many such points.}
In $V\times\mathbb P^1$ mark distinct closed points $z_j$ with residue
fields $F_j$. Use $x_j$ in the first coordinate and a primitive
element of $F_j/K$ in the second. Translating the latter by elements of
$K$ permits repetitions of fields and prescribed images at distinct
points.

Let $h=g(V)$. Fix a very ample line bundle $L$ on $V$ over $K$.
Write $N=\sum_j[F_j:K]$. Choose a prime $b>\max(2M,2N)$,
as large as needed for the required bounds, and $r\ge 2N+1$
with $a=r\deg L>b$. We claim that
$|L^r\boxtimes\mathcal O_{\mathbb P^1}(b)|$ has a smooth member
$C_0$ through all the marked points.

Indeed, over $\overline K$ set $\mathcal A=L\boxtimes\mathcal O(1)$.
At a geometric marked point $z$, for each other mark $w$ choose
a section of $\mathcal A$ vanishing at $w$ and nonzero at $z$.
Multiply their squares by a section vanishing at $z$ with a chosen
differential there. The remaining powers in both coordinates are
nonnegative and can be filled by a section nonzero at $z$. After
rescaling, this prescribes any differential at $z$ with zero first
jets at all other marks. Away from the marks the same product over
all marks gives a section nonzero at any specified point. Bertini
in characteristic zero and the infinitude of $K$ now give $C_0$.
It is geometrically integral. Indeed, the fiber classes span the
numerical divisor group by the projective bundle formula. Any
decomposition into two nonzero effective divisors has nonnegative
bidegrees $(a_1,b_1),(a_2,b_2)$ summing to $(a,b)$, so their
intersection $a_1b_2+a_2b_1$ is positive, contrary to smoothness.

The projection $C_0\to V$ has degree $b$, and adjunction gives genus
$bh+(a-1)(b-1)$. If $C_{0,\overline K}$ admitted a map to
$\mathbb P^1$ of degree $1\le u<b$, pairing it with the projection to
$V_{\overline K}$ would give a birational map onto the image,
since the generic degree divides both $u$ and the prime $b$.
That image has arithmetic genus $bh+(u-1)(b-1)$ by the same
adjunction formula, smaller than the genus of its normalization.
Hence the geometric gonality is at least $b$.
Apply the Faltings--Frey theorem \cite{Frey},
\cite[Theorem~9]{EHK} for each $1\le d\le M$. Since $b>2d$, the
set $\mathcal Z$ of all closed points of degree at most $M$ on
$C_0$ is finite.

\emph{Step 2. A cover retaining just the marked points.}
We adapt the use of ramification in the proof of
\cite[Theorem~1.1]{PoonenCount}. Choose a closed point
$z_*\notin\mathcal Z$ and put $q=M+1$. By weak approximation
in $K(C_0)$ choose $f$ with a simple zero at $z_*$ and at every
mark, prescribing a local parameter modulo the square of each
maximal ideal. At each unmarked $z\in\mathcal Z$, prescribe for
$f$ a nonzero residue $c_z\in\kappa(z)$ of valuation one at a
finite place of the number field $\kappa(z)$.

Normalize $C_0$ in $y^q=f$. The simple zero at $z_*$ persists at
each geometric point above it. Eisenstein's criterion there gives
geometric irreducibility, even for an empty list of marks.
The normalization $C$ is a smooth projective curve. At a marked
point the local equation is Eisenstein and the local ring upstairs
is a discrete valuation ring with uniformizer $y$. There is exactly
one lift, with unchanged residue field. At an unmarked
$z\in\mathcal Z$ the equation defines a finite \'etale cover
near $z$, and $y^q-c_z$ is irreducible by Eisenstein at the chosen
number-field place. Its unique closed point has degree
$q[\kappa(z):K]>M$ over $K$. A point outside $\mathcal Z$ cannot
have a lift of degree at most $M$. Composing with $C_0\to V$
gives $\pi$ and the prescribed images.

Finally geometric gonality cannot decrease under a finite cover of
curves. Indeed a pencil upstairs gives linearly equivalent divisors
of the same degree downstairs by pushing forward its fibers, using
the norm on principal divisors. These effective divisors vary since
their supports together cover the base curve. Taking two distinct
ones and removing their common part gives a pencil of at most the
original degree downstairs. Thus $b$ gives the desired gonality
bound. The genus can also be made arbitrarily large by
Riemann--Hurwitz.
\end{proof}

\subsection{Divisibility in all degrees}

Choose cyclic extensions $E_\lambda/K$ of degrees $m_\lambda$,
jointly linearly disjoint over $K$. For degree one use $K$.
For each successive degree $m>1$, take a rational prime
$\ell\equiv1\bmod m$ unramified in the compositum of $K$ and
the fields chosen so far, using Dirichlet's theorem. The degree-$m$
subfield of $\QQ(\zeta_\ell)$ is totally ramified at $\ell$,
as is every nontrivial subfield. Its intersection with the previous
compositum is $\QQ$. Since it is Galois, adjoining it to $K$
gives the required next field. In particular the tensor product
of any subfamily over $K$ is a field.

\Needspace{8\baselineskip}
\begin{lemma}[A curve with prescribed divisibility]\label{lem:fixedindex}
For each proper $H$ there is a smooth projective geometrically
integral curve $V_H/K$ with $V_H(E_\lambda)\ne\varnothing$ for
every label assigned to $H$. If $L$ is $K$ or an $E_\lambda$
whose label is not assigned to $H$, then
\[
       V_H(W)\ne\varnothing\quad\Longrightarrow\quad
       \delta_H\mid[W:L]\qquad(W/L\text{ finite}).
\]
\end{lemma}
\begin{proof}
For $d=\delta_H=1$ take $\mathbb P^1$. Suppose $d>1$. In the
Galois group of the compositum, choose a generator in each
coordinate assigned to $H$ and the identity in all other
coordinates. Joint disjointness identifies the group with the
full direct product. Chebotarev gives two distinct unramified
finite places $v_1,v_2$ of $K$ with this Frobenius element.

Let $\alpha$ be the Brauer class with local invariants $1/d,-1/d$
at $v_1,v_2$ and zero elsewhere. The global invariant theorem
gives the class and a division algebra of degree $d$ representing
it. For a finite extension $E/K$ and $w\mid v$, restriction satisfies
\[
 \inv_w(\alpha_E)=[E_w:K_v]\inv_v(\alpha)
                         \quad\text{in }\QQ/\ZZ.
\]
See \cite[Theorems~1.5.34(ii) and 1.5.36(i),(iv)]{Poonen}.
The associated Severi--Brauer variety $Y_H$ has a point over a
field exactly when that field splits the class
\cite[Section~4.5, especially Proposition~4.5.10]{Poonen}.
Each assigned $E_\lambda$ has local degree $m_\lambda$ at
both places. Since $d\mid m_\lambda$, all invariants vanish upon
restriction, so $Y_H(E_\lambda)\ne\varnothing$.

For $L$ as in the statement, $v_1$ splits completely in $L$.
Fix \emph{one} place $v'\mid v_1$ of $L$. Its invariant still
has order $d$. If $W/L$ supplies a point of $Y_H$, each local
degree $[W_w:L_{v'}]$ for $w\mid v'$ is divisible by $d$.
Their sum is $[W:L]$.

When $d=2$ take $V_H=Y_H$. For $d>2$ choose one $E_\lambda$-point
for each assigned label and take the finite reduced set of their
images. Cut $Y_H$ down to a curve through this set by successive
general sections of sufficiently high powers of a very ample line
bundle. The sections through the set have no other base points and
allow arbitrary first derivatives there, by the same product of
sections as in Lemma~\ref{lem:exactlow}. Bertini gives smooth
sections over $K$ and ample divisors on a geometrically integral
smooth projective variety of dimension at least two are geometrically
connected. Indeed, for such a high-degree cut $D$ on $Y$ over
$\overline K$, Serre duality and vanishing give
$H^1(Y,\mathcal O_Y(-D))=0$. The restriction sequence then gives
$H^0(D,\mathcal O_D)=\overline K$. Thus each smooth cut is
geometrically integral. The inclusion
$V_H\to Y_H$ preserves the divisibility just proved.
\end{proof}

\subsection{The same field for every target}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:monoid}]
Assume \eqref{eq:lcm}. Choose an integer $D_0\ge1$ so that in every entry
all multiples of $g(A,B)$ above $D_0$ belong to $S(A,B)$. Put
\[
          h=\max_\lambda m_\lambda,\qquad M=D_0h.
\]
Apply Lemma~\ref{lem:exactlow} to each $V_H$ with exactly the
list of the fields assigned to $H$, using a chosen point over
each field from Lemma~\ref{lem:fixedindex}. Denote the resulting
curves by $Z_H$. At each step choose the genus and geometric
gonality above both the prescribed bound and all previously chosen
values of these invariants. Form the
$X_i$ by \eqref{eq:factors}.

For $A\ne\varnothing$ and any $m\in M(\varnothing,A)$ take
$L=E_{(\varnothing,A,m)}$. Every factor of $P_A$ carries the
corresponding mark. The tuple of marked points therefore gives
a closed point of degree exactly $m$ on $P_A$, since even one
coordinate has residue field $L$. For $A=\varnothing$ use $L=K$.
We prove, for every $B$, that
\begin{equation}\label{eq:sandwich}
 S(A,B)\subseteq\mathcal D_X(A,B)\subseteq
            \mathcal D_L(P_B)\subseteq S(A,B).
\end{equation}

\emph{Supplying the generators.}
Take any extension $F/K$ with $P_A(F)\ne\varnothing$.
If $B\subseteq A$ then $P_B(F)\ne\varnothing$ as well.
Otherwise, for each $m'\in M(A,A\cup B)$ the field with label
$\lambda=(A,A\cup B,m')$ supplies marked points on every missing
factor. All other factors have $F$-points. Thus $P_B$ has a
point over the finite \'etale $F$-algebra $F\otimes_K E_\lambda$
of rank $m'$. Pushing its components forward gives an effective
cycle of degree $m'$. These degrees generate $S(A,B)$, proving
the first inclusion. The second holds since $P_A(L)\ne\varnothing$.

\emph{Excluding degrees above the cutoff.}
Let $W/L$ be finite of degree $e$ and suppose $P_B(W)\ne\varnothing$.
Each $H\in R(A,B)$ contains $A$, so the label defining $L$, if
any, is not assigned to $H$. Projection to $Z_H$ and the map
$Z_H\to V_H$ show that $\delta_H\mid e$ by
Lemma~\ref{lem:fixedindex}. Formula~\eqref{eq:delta} gives
$g(A,B)\mid e$. If $e>D_0$, this implies $e\in S(A,B)$.

\emph{Excluding the remaining gaps.}
Suppose $e\le D_0$. Now $[W:K]\le D_0h=M$. For each
$H\in R(A,B)$ the projected $W$-point of $Z_H$ lies over a
mark, so $W$ contains a copy of some $E_\lambda$ assigned to $H$.
These labels cover $R(A,B)$. Keep one embedding for each distinct
label, obtaining a set $\Lambda$ that avoids the label of $L$ if
there is one. Distinct labels of the same degree are retained
separately.
The natural homomorphism
\[
          L\otimes_K\bigotimes_{\lambda\in\Lambda} E_\lambda
                          \longrightarrow W
\]
is injective because its source is a field. Therefore
$\prod_{\lambda\in\Lambda}m_\lambda\mid e$. The product belongs
to $S(A,B)$ by Lemma~\ref{lem:chain}, hence so does $e$.
This applies to every residue degree and thus to every effective
degree over $L$, completing \eqref{eq:sandwich}. Taking the least
positive generator for each nonempty source gives
\eqref{eq:sharpfield}. All choices use the same curves.
\end{proof}

\Needspace{14\baselineskip}
\section{Point implications and individual closed points}\label{sec:apps}

A closure operator on $[n]$ is an extensive, monotone, idempotent
map on its subsets. The ordinary closure of $A$ consists of those
$j$ such that $P_A(F)\ne\varnothing$ implies $X_j(F)\ne\varnothing$
for every $F/K$. For the prime-local closure replace both point
conditions by existence of an effective zero-cycle of degree prime
to $p$. These are closure operators. Each condition on a product is
equivalent to the conditions on its factors, using projections and
exterior products for cycles.

The prime-local relation is dominance modulo $p$
\cite[Definition~4]{DC}. Indeed, a closed point of degree prime
to $p$ on $(P_B)_{K(P_A)}$ gives a correspondence of multiplicity
prime to $p$ by taking its closure in $P_A\times P_B$. Conversely
the generic fiber of such a correspondence gives a zero-cycle of
degree prime to $p$, hence a component of degree prime to $p$.

\begin{corollary}[All ordinary and prime-local implications]
\label{cor:allclosures}
Let $\mathrm{cl}_0$ and $\mathrm{cl}_p$ for the primes $p$ be
closure operators on $[n]$. They arise respectively from point
implications and all prime-to-$p$ zero-cycle implications on a
single list of varieties if and only if
\[
 \mathrm{cl}_0(A)\subseteq\mathrm{cl}_p(A)\quad\text{for all }A,p,
 \qquad
 \mathrm{cl}_p(A)=[n]\quad\text{for all }A\text{ and almost all }p.
\]
Products of curves over any prescribed number field suffice.
\end{corollary}
\begin{proof}
A prime-local implication is equivalent to
$p\nmid\ind((P_B)_{K(P_A)})$. Necessity follows at the generic
point. Conversely, suppose $P_A$ has a point over a finite extension
$E/F$ of degree prime to $p$. By \eqref{eq:wholeD}, $P_B$ then has
a point over a further extension of degree prime to $p$. The degrees
multiply. An ordinary implication gives $1\in\mathcal D_X(A,B)$,
proving the inclusion. Only primes dividing $\ind(P_{[n]})$ can
give a nontrivial prime-local closure.

Conversely set $i(A,B)=\prod_{p:\,B\not\subseteq\mathrm{cl}_p(A)}p$.
Each prime dividing $i(A,C)$ divides at least one of $i(A,B)$
and $i(B,C)$ by transitivity of the corresponding closure.
Take $S(A,B)=i(A,B)\mathbb N_0$, deleting the element one
precisely when $B\not\subseteq\mathrm{cl}_0(A)$. When the ordinary
implication holds the inclusion assumption gives $i(A,B)=1$.
The resulting monoids satisfy \eqref{eq:monoidaxioms} since a product
is one only if both factors are one. Deleting one preserves the
gcd. The total index is squarefree, so Theorem~\ref{thm:monoid}
realizes both kinds of implications.
\end{proof}

\Needspace{12\baselineskip}
\begin{example}[A minimum source field need not attain the row]\label{ex:quadratic}
Let $E/K$ be quadratic with $K$ a number field.
By Lemma~\ref{lem:exactlow} with $M=2$, choose curves $C,D$
each having just one closed point of degree at most two, with
residue field $E$, and choose $g(D)>g(C)>1$. Any quadratic
extension giving a point on $C$ is isomorphic to $E$ over $K$,
so it gives a point on $D$. Yet $D(K(C))=\varnothing$. Indeed,
a point would extend to a morphism $C\to D$. A constant morphism
would give a $K$-point of $D$ since $H^0(C,\mathcal O_C)=K$,
and Riemann--Hurwitz excludes a
nonconstant one. Thus for $X_1=C$, $X_2=D$,
\[
    o_E^{(0)}(D)=1,\qquad
    d_0^X(\{1\},\{2\})=o_{K(C)}^{(0)}(D)=2,
\]
where the upper bound follows from the quadratic point on $D$.
This explains the existence quantifier in \eqref{eq:mainfield}.
\end{example}

\begin{corollary}[Individual points up to any fixed bound]\label{cor:individual}
Under the sufficient hypotheses of Theorem~\ref{thm:monoid},
fix an integer $N\ge1$ before choosing the realization. For every $A$, every
nonempty $B$ and either $F=L_A$ or $F=K(P_A)$ one may arrange
simultaneously that
\[
 \{[\kappa(x):F]:x\text{ closed in }(P_B)_F\}\cap\{1,\ldots,N\}
      = S(A,B)\cap\{1,\ldots,N\}.
\]
\end{corollary}
\begin{proof}
Include all positive elements up to $N$ of $S(T,D)$ in each
$M(T,D)$ before the construction. Also choose cyclic extensions
$E_j^*/K$ of degree $j$ for $1\le j\le N$, jointly linearly
disjoint with each other and all the label fields, by the same
cyclotomic construction. Use Lemma~\ref{lem:exactlow} with
target $\mathbb P^1$ to give one more curve $Z_*$ points with
these exact residue fields, including a $K$-point. Choose both its genus
and its gonality larger than the previous bounds and values.
Adjoin $Z_*$ as a factor of every $X_i$. Projection and the
$K$-point give maps in both directions between each old product
and the enlarged one. This preserves all the effective tables and
the equalities at $L_A$. Here $P_A$ and its function field refer
to the enlarged product.

If $B\not\subseteq A$ and $m\in S(A,B)\cap\{1,\ldots,N\}$, use
the single label $(A,A\cup B,m)$. Its field remains of degree $m$
after base change to $F$. For $L_A$ this is immediate if
$A=\varnothing$, and otherwise follows from disjointness since
the source label is different. For $K(P_A)$ it follows from
geometric integrality. Use the mark on every missing factor and
$F$-points on the others. At least one missing factor has residue
degree exactly $m$, so the tuple does also. If
$\varnothing\ne B\subseteq A$, use the point with field $E_m^*$
on a copy of $Z_*$ and $F$-points elsewhere. In both cases, if $E$ denotes the chosen
degree-$m$ field, the tuple is defined over $F\otimes_K E$ and
one coordinate already has that full residue field. The reverse inclusion
follows from \eqref{eq:sharpfield} and Lemma~\ref{lem:rowgeneric}.
\end{proof}

Two qualifications are essential. The empty target is a point of
degree one. Also, a field giving the source a point could be
algebraically closed, so the assertion for individual degrees cannot
extend to all such fields.

\begin{corollary}[Any finite window of effective degrees]
\label{cor:window}
Fix an integer $D\ge1$. Subsets of $\{0,\ldots,D\}$ containing zero occur
as the truncations of \eqref{eq:wholeD} over any prescribed number field exactly when
they are closed under addition up to $D$ and satisfy
\eqref{eq:monoidaxioms} with both sides truncated at $D$.
All subproducts can simultaneously have index one. For nonempty
targets the same windows, with zero omitted, can also be realized by
individual closed points over the two fields of
Corollary~\ref{cor:individual}.
\end{corollary}
\begin{proof}
Adjoin all integers greater than $D$ to each entry. The axioms
continue to hold because a sum involving a larger integer stays
larger, as does a product unless it is zero. All gcds are one.
Apply Theorem~\ref{thm:monoid} and
Corollary~\ref{cor:individual} with $N=D$.
\end{proof}

\Needspace{12\baselineskip}
\begin{example}[All minimum point degrees can miss the last gap]
\label{ex:lastgap}
For every $m\ge3$ let
\[
         S=\langle m,m+1\rangle,\qquad
         S'=\langle m,m+1,m^2-m-1\rangle .
\]
In residue $r$ modulo $m$, $0\le r<m$, the smallest element of
$S$ is $r(m+1)$. The last missing degree in a nonzero residue
class is $r(m+1)-m$, with maximum $m^2-m-1$. Adjoining that
maximum fills exactly one gap. Both have index one. For every prime $p$, both have
the same least positive degree prime to $p$, namely $m$ if
$p\nmid m$ and $m+1$ otherwise.

Both monoids occur on curves over $\QQ$. Apply
Lemma~\ref{lem:exactlow} to a split
projective line, marking one closed point field for each displayed
generator and taking the cutoff above $m^2-m-1$. Every larger
degree already belongs to both monoids, so additional closed points
cannot enlarge either of them. The common positive
minima are actual point degrees by minimality. The last gap can thus
be arbitrarily far out while all the minimum point-degree tests
agree. This compares the numerical tests and makes no claim that
the two curves have the same point spectrum over all extensions.
\end{example}

\section{Two factors beyond the lcm condition}\label{sec:boundary}

The second pair of genus-three curves in
\cite[Remark~3.7]{Berg} already shows that \eqref{eq:lcm} is
unnecessary. Each has index two and a degree-two point, and
the product has index four. Their proof also separates the contributions
of residue degree and ramification. Thus the three nontrivial empty-source
entries are $2\NN_0,2\NN_0,4\NN_0$, using exterior products.
For either singleton source the missing factor has effective
degrees containing $2\NN_0$ by \eqref{eq:mono}. Multiplication
by two must land in $4\NN_0$ by \eqref{eq:monoidaxioms}, giving
equality. This recovers Example~\ref{ex:scope} for $p=2$.

For related local constructions, Clark
\cite[Main Theorem~(a)]{ClarkLocal} prescribes splitting by an
unramified extension in genus one, and
\cite[Sections~3.2 and~3.4]{ClarkWC} uses products of torsors to
obtain large indices. Here two explicit equations impose independent
conditions on the residue degree and the ramification index at the
same place. This gives the full conditional table for arbitrary
factor indices over a prescribed number field.

\begin{proposition}[Two prescribed indices]\label{prop:two}
Let $K$ be a number field, $c_1=m\ge2$, $c_2=b\ge2$ and
$c(T)=\prod_{i\in T}c_i$ for $T\subseteq\{1,2\}$. There exist two
smooth projective geometrically integral curves $X_1,X_2$ over $K$
and fields $L_A/K$ of degree $c(A)$ giving points on $P_A$ such that
\[
 \mathcal D_X(A,B)=\mathcal D_{L_A}(P_B)=c(B\setminus A)\NN_0
                 \qquad(A,B\subseteq\{1,2\}).
\]
This assertion imposes no cyclicity requirement on the fields $L_A$.
\end{proposition}
\begin{proof}
Choose an odd rational prime $\ell$ splitting completely in the
Galois closure of $K(\zeta_m)$ over $\QQ$, by Chebotarev. Fix a
place $v\mid\ell$ of $K$. Then $K_v=\QQ_\ell$ and $m\mid\ell-1$.
Choose a positive integer $a$ whose reduction generates
$\mathbb F_\ell^\times$. Take $X_1$ to be the smooth projective
model of
\[
             y^m=a\bigl((x^m-a)^m+\ell\bigr).
\]
The only possible multiple roots are $0$ and the roots of
$x^m-a$. At $0$ the polynomial is a unit at $v$, and at each
root of $x^m-a$ its value is $a\ell$, so all roots are simple. Eisenstein at a geometric root
gives geometric irreducibility. At infinity $t=1/x$ and $Y=y/x^m$
give the smooth chart $Y^m=a((1-at^m)^m+\ell t^{m^2})$.
In particular $X_1$ has a point over $K(\sqrt[m]{a})$.

Take $X_2$ in $\mathbb P^3$ to be the intersection
\[
       x_0^b=\ell(x_2^b+x_3^b),\qquad
       x_1^b=\ell(x_2^b+2x_3^b).
\]
Any two columns of the coefficient matrix in the $x_i^b$ are
independent. Thus at least three coordinates are nonzero at
each geometric point, and the Jacobian has rank two. This smooth
complete intersection is geometrically connected, hence geometrically
integral. It has the point $[\sqrt[b]{\ell}:\sqrt[b]{\ell}:1:0]$.

Let $W/K$ be finite and $w\mid v$ have residue degree $f$ and
ramification index $e$. If $\bar a$ is an $m$th power in
$\mathbb F_{\ell^f}$, taking norms shows that $\bar a^f$ is an
$m$th power in $\mathbb F_\ell$, so $m\mid f$. Suppose $m\nmid f$.
For integral $x$ the reduction of $x^m-a$ is nonzero, and reducing
$y/(x^m-a)$ would give an $m$th root of $\bar a$. For nonintegral
$x$ or a point at infinity, $t$ reduces to zero and $Y$ gives
the same contradiction. Hence $X_1(W_w)\ne\varnothing$ forces
$m\mid f$. For a point of $X_2$ scale $x_2,x_3$ to be integral,
at least one a unit. The two parenthesized sums cannot both vanish
modulo $w$, so one of the two $b$th powers has valuation $e$.
Thus $b\mid e$. In particular these two divisibilities constrain
different factors of the local degree, even if $m$ and $b$
share prime divisors.

If $P_T(W)\ne\varnothing$, it follows that $c(T)$ divides
$[W:K]=\sum_{w\mid v}e_wf_w$. Let $L_T$ be the compositum of the
displayed point fields for $i\in T$, with $L_\varnothing=K$.
It has degree at most $c(T)$ and therefore exactly $c(T)$.
Every finite $W/L_A$ supplying $P_B$ supplies $P_{A\cup B}$,
so $c(B\setminus A)\mid[W:L_A]$. Conversely, over any $F/K$
supplying $P_A$, the finite \'etale algebra
$F\otimes_K L_{B\setminus A}$ gives an effective cycle of degree
$c(B\setminus A)$ on $P_B$. These two inclusions prove the assertion.
\end{proof}

For $m=b=2$ over $\QQ$ one can take $\ell=3$ and $a=2$.
The displayed fields for the two singleton sources are
$\QQ(\sqrt2)$ and $\QQ(\sqrt3)$, with biquadratic compositum.
The two successive indices along $\varnothing,\{1\},\{1,2\}$ are
both two, whereas the direct index is four. More generally,
\eqref{eq:lcm} fails for this table whenever $\gcd(m,b)>1$.

\section*{AI use declaration}
OpenAI's ChatGPT assisted in developing and checking mathematical
arguments, comparing the literature, and drafting and revising the text.

\end{document}